\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\numberwithin{equation}{section}
\hypersetup{pdftitle={The four-particle cut from the monodromy of a Domb period},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[The four-particle cut from a Domb period]{The four-particle cut from the monodromy of a Domb period}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}

\begin{abstract}
The primitive of a Domb period has a first cut at $4$. In the same variable the equal-mass three-loop banana in two dimensions first produces four particles at $16$. We recover the latter spectral density by the variation of the derivative of the primitive around $16$, with all constants fixed by normalized angular measure and unnormalized rapidity measure. On the real axis this gives a cancellation between two branches of the planar four-step density. For arbitrary positive masses and any number of steps we also give a variation formula for the compact Cauchy transform on the entire physical interval. For four unit masses it relates the two endpoint variations by inversion. Among four positive masses the corresponding cancellation between the two highest critical values with a constant multiplier characterises equal masses. Already three continuous derivatives at the upper endpoint force equality.
\end{abstract}
\maketitle

\section{Two cuts of one differential equation}
Write $D_n=\sum_{i_1+\cdots+i_4=n}\binom n{i_1,i_2,i_3,i_4}^2$. We study the primitive and its derivative
\[
 J(t)=\frac12\sum_{n\ge0}\frac{D_n t^{n+1}}{64^n(n+1)},\qquad F(t)=J'(t).
\]
For independent uniform angles let $k(u)$ be the density of $|1+\sum_{j=1}^3 e^{i\theta_j}|^2$. If $p_4$ denotes the distance density in \cite{bswz}, then $k(u)=p_4(\sqrt u)/(2\sqrt u)$. For real rapidities put
\[
 V(y)=(1+\textstyle\sum_{j=1}^3 e^{y_j})(1+\textstyle\sum_{j=1}^3 e^{-y_j}),
 \qquad
 \rho(T)=\int_{\mathbb R^3}\delta(T-V(y))\,d^3y .
\]
Our normalization of the equal-mass three-loop integral is that of \cite[Theorem 2.2.1]{bkv},
\[
 I(t)=\int_{\mathbb R^3}\frac{d^3y}{V(y)-t},
 \qquad \Im I(T+i0)=\pi\rho(T)\quad(T>16).
\]
Indeed the substitution $x_i=e^{y_i}$ gives the projective integral, and the imaginary part is the Poisson kernel limit. No powers of $2\pi$ are included in the rapidity measure. Fixing one rapidity removes the common boost. The function $V$ is the squared invariant mass in units of the particle mass.

\begin{theorem}\label{branch}
Continue $F$ from zero through the upper half-plane. At $T>16$ let $M_{16}$ denote continuation of this local branch once around $16$, on a path to a small circle and back along the interval without winding about $4$. Then
\begin{equation}\label{var}
 \rho(T)=\frac{\pi^2}{2}(M_{16}F-F)(T).
\end{equation}
For $4<T<16$ the function
\begin{equation}\label{cancel}
 \frac{4}{T} k(64/T)+ k(T)
\end{equation}
extends real analytically through $T=16$ from the left. For $T\downarrow16$,
\[
 \rho(T)=\frac{\pi}{2}\sqrt{T-16}\left(1+O(T-16)\right).
\]
\end{theorem}

The primitive in \cite{PG19} motivates the comparison. The three-loop banana and its inhomogeneous equation are treated with the same rapidity convention in \cite{PG15,PG17}. The planar density and its differential equation are classical \cite{bswz}. Relations between random walks and Bessel moments by Wick rotation have been studied in \cite{zhou}. We use the inhomogeneous equation of \cite{bkv} and compare particular branches with their measure normalizations. The physical amplitude is $I$, so the discontinuity at $4$ cannot be interpreted as production at that energy.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=7mm and 7mm]
\node[outside] (a) {Planar endpoint\\$u=16$};
\node[inside,right=of a] (b) {Planar saddle\\$u=4$};
\node[outside,right=of b] (c) {Rapidity minimum\\$T=16$};
\node[inside,below=of a] (d) {First cut of $J$\\$T=4$};
\node[inside,below=of b] (e) {Variation of $J'$\\around $16$};
\node[result,below=of c] (f) {Four-particle\\spectral density};
\draw[arr] (a)--(d);\draw[arr] (b)--(e);\draw[arr] (c)--(f);\draw[arr] (e)--(f);
\draw[arr] (a) to[bend left=24] node[above,font=\small] {local continuation} (c);
\end{tikzpicture}
\caption{The reciprocal variable $64/T$ exchanges the two compact critical values. Only the right-hand column is on the physical production cut.}
\end{figure}

\section{Endpoint continuation for positive masses}
Take $N=d+1\ge2$ positive masses $m_0,\dots,m_d$, $M=\sum m_j$, and set $\theta_0=y_0=0$. Define
\[
 U_m=\left|\sum_{j=0}^d m_j e^{i\theta_j}\right|^2,\qquad
 V_m=\left(\sum_{j=0}^d m_j e^{y_j}\right)
     \left(\sum_{j=0}^d m_j e^{-y_j}\right).
\]
Write $k_m$ for the density of $U_m$ under uniform independent angles and $\rho_m$ for that of $V_m$ under Lebesgue measure in the $d$ free rapidities. The local comparison below is the squared-energy form of the endpoint calculation in \cite{PG23}. We include it to fix the phase of continuation. That work also gives the exact radius $4m_*(M-m_*)$ of the common normalised series, where $m_*=\min_i m_i$.

\begin{proposition}\label{rotate}
There is a common real analytic germ $A_m$ at zero such that for small $h>0$,
\begin{align*}
 (2\pi)^d k_m(M^2-h)&=h^{d/2-1} A_m(h),\\
 \rho_m(M^2+h)&=h^{d/2-1} A_m(-h),\\
 A_m(0)&=\frac{\pi^{d/2}}
 {\Gamma(d/2)\sqrt{M^{d-1}\prod_{j=0}^d m_j}} .
\end{align*}
\end{proposition}
\begin{proof}
The two extremal points are unique by the triangle and Cauchy inequalities. Compactness of the torus and properness of $V_m$ localize both densities. The function $f(\theta)=M^2-U_m(\theta)$ is even and analytic. Its quadratic matrix is $Q=M\operatorname{diag}(m_1,\ldots,m_d)-vv^{\rm t}$ for $v=(m_1,\ldots,m_d)^{\rm t}$. The determinant lemma gives $\det Q=M^{d-1}\prod m_j$.

Write $f=\theta^{\rm t}Q(\theta)\theta$ by the integral Taylor formula with an even analytic symmetric matrix $Q(\theta)$ equal to $Q$ at zero. Its local positive square root gives the odd chart $w=Q(\theta)^{1/2}\theta$, with odd inverse $\theta=g(w)$. Since $V_m(y)-M^2=-f(iy)$, the inverse chart for the minimum is $g(iw)/i$, real for real $w$. Its Jacobian determinant equals $\det g'(iw)$. Polar integration gives
\[
 A_m(h)=\tfrac12\int_{S^{d-1}}\det g'(\sqrt h\,\xi)\,d\xi.
\]
Evenness and local uniform convergence give analyticity and the second formula by substitution. The value at zero follows from the area of the sphere.
\end{proof}

\section{A saddle and the reciprocal coordinate}
By multinomial expansion the moments of $k$ are $D_n$. The geometric series and then continuation give
\[
 F(t)=\frac12\int_0^{16}\frac{k(u)}{1-tu/64}\,du,\qquad
 \Im F(T+i0)=\frac{32\pi}T k(64/T)\quad(T>4).
\]
In particular $J(0)=0$ and
$\Im J(T+i0)=32\pi\int_{64/T}^{16} k(u)\,du/u$.
By Proposition~\ref{rotate}, $k(16-h)\sim\sqrt h/(16\pi^2)$ and $\Im J(T+i0)\sim 2(T-4)^{3/2}/(3\pi)$ at the first threshold.

\begin{lemma}\label{saddle}
Up to a smooth function, the leading singularity of $k(4+h)$ is
$-\sqrt{h_+}/(2\pi^2)$, with error $O(|h|^{3/2})$, where $h_+=\max(h,0)$.
\end{lemma}
\begin{proof}
At a positive critical value all four steps are parallel or antiparallel to the resultant. At $4$ one of them is reversed, giving four points. Move the fixed angle to a positive step by permutation and rotation, a unimodular change of angular variables. With signs $v=(-1,1,1)^{\rm t}$ the quadratic matrix for $U-4$ is $vv^{\rm t}-2\operatorname{diag}(v)$. Its determinant is $4$ and the signature is one positive and two negative. In Morse coordinates $h=x^2-y^2-z^2$ the unsigned Jacobian at zero is $1/2$. Integrating first in the polar radius of $(y,z)$ gives a factor $\pi$ and the constraint $x^2\ge h$. Removing $|x|<\sqrt h$ for $h>0$ thus subtracts $2\pi\sqrt h$ times the Jacobian. After angular averaging the density in the integrand is smooth in $x$ and $x^2-h$ near zero. The linear term in $x$ integrates to zero over the removed interval. A smooth cutoff equal to one near zero changes only the smooth part by regularity away from the critical point. Multiplying by $4/(2\pi)^3$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{branch}]
Both $F$ and $\rho$ solve $\mathcal L f=0$ on their regular intervals with
\begin{align*}
 \mathcal L={}&t^2(t-4)(t-16)\partial_t^3+6t(t^2-15t+32)\partial_t^2\\
 &+(7t^2-68t+64)\partial_t+t-4 .
\end{align*}
For $\rho$ take the jump of $\mathcal L I=-24$ in \cite{bkv}. For $F$ substitute the Domb recurrence \cite{bswz}
\[
 n^3D_n=2(2n-1)(5n^2-5n+2)D_{n-1}-64(n-1)^3D_{n-2}
\]
with $D_0=1,D_{-1}=0$.
At $t=16$ the indicial roots are $0,1/2,1$. There are two analytic solutions with free value and derivative since at each Taylor coefficient the next derivative of order at least two has nonzero multiplier. Frobenius theory supplies the third solution $S(t)=\sqrt{t-16}\,L(t-16)$ with $L$ analytic, real and $L(0)=1$. Take the square root positive on the right and continue to the left through the upper half-plane. By Proposition~\ref{rotate},
\[
 \rho(T)=\frac{\pi}{2} S(T)\quad(T>16),\qquad
 k(T)=\frac{\sqrt{16-T}}{16\pi^2}L(T-16)\quad(T<16\text{ near }16).
\]
The first identity extends along the entire positive production interval by the equation. Write $F=F_0+c S$ near $16$ with $F_0$ analytic. Above $16$, the absence of a square-root term in $\Im F$ by Lemma~\ref{saddle} forces $\Im c=0$. Below $16$, since $64/T-4\sim(16-T)/4$, the coefficient of $\sqrt{16-T}$ in $\Im F$ is $-1/(2\pi)$. Thus $c=-1/(2\pi)$. Monodromy reverses $S$ and fixes $F_0$, proving \eqref{var}. Below $16$ the singular part of $\Im F$ is $-8\pi k(T)$, yielding \eqref{cancel} to all orders.
\end{proof}

\section{A variation formula for any number of positive masses}
For $T>M^2$ define the compact Cauchy transform and the counterclockwise variation by
\[
 B_m(T)=\int\frac{k_m(u)}{T-u}\,du,\qquad
 \operatorname{Var}_{M^2} B_m=(M_{M^2}-1)B_m .
\]
Start on the right of the largest endpoint, move to a small circle around it, go around once with positive orientation, then retrace the path. We use the integral of the angular probability on its entire support. Set $\nu=d/2-1$.

\begin{theorem}\label{anymass}
For all positive masses, all $d\ge1$, and all real $T>M^2$ one has
\[
 \operatorname{Var}_{M^2}B_m(T)=
 -\frac{2\pi i\,e^{i\pi\nu}}{(2\pi)^d}\,\rho_m(T).
\]
Thus continuation of the compact period about its outer endpoint recovers the full production interval, without using an equal-mass differential equation.
\end{theorem}
\begin{proof}
On the interval just to the left of $M^2$ the upper boundary value minus the lower one equals $-2\pi i k_m$. Indeed isolate a small interior interval around the point of evaluation and integrate its constant density term explicitly. The analytic difference quotient leaves no jump. After traversing the upper half of the circle, continuation across this interval equals the lower branch plus this jump. The jump itself is then continued back to the right through the lower half-plane. The local variable $M^2-T$ acquires argument $+\pi$. Proposition~\ref{rotate} therefore gives precisely the displayed coefficient, including when $\nu$ is integral.

For continuation along the entire right ray, write
\[
 V_m(y)-M^2=2\sum_{i<j}m_i m_j(\cosh(y_i-y_j)-1).
\]
For every direction $\xi\in S^{d-1}$ its radial derivative at $y=r\xi$ is positive for $r>0$, since $\xi_0=0$ and at least one difference is nonzero. The function is proper. The unique solution $r=r(T,\xi)$ to $V_m(r\xi)=T$ is real analytic locally by the implicit function theorem. Its local analytic dependence on $T$ is uniform on the compact sphere, on any fixed compact subinterval of $T>M^2$. The formula
\[
 \rho_m(T)=\int_{S^{d-1}}
 \frac{r(T,\xi)^{d-1}}{\partial_r V_m(r(T,\xi)\xi)}\,d\xi
\]
continues the jump along the full ray. The starting branch $B_m$ is already analytic there. This proves the variation formula.
\end{proof}

\begin{corollary}\label{twoedges}
For four unit masses and $T>16$ the two endpoint variations of $F$ satisfy
\[
 (M_{16}-1)F(T)=\frac{16}{T}(M_4-1)F(64/T),
\]
using the upper branch for the left side and the original series on the right.
\end{corollary}
\begin{proof}
Here $\nu=1/2$ and $F(64/T)=T B_m(T)/2$. Inversion is holomorphic and preserves the orientation of a sufficiently small loop. Hence $\rho(T)=(8\pi^2/T)(M_4-1)F(64/T)$. Compare with \eqref{var}.
\end{proof}

The general formula uses the outer maximum. The reciprocal relation also uses the saddle and the equal-mass Picard--Fuchs equation. Maximal cuts as homogeneous solutions and dispersion for unequal masses are established topics \cite{pt,kr}. The comparison above specifies the variation of the compact angular transform with the rapidity normalization, including its phase.

\section{Rigidity of the reciprocal cancellation}\label{rigidaxis}
Consider four arbitrary positive masses. The largest angular critical value is $M^2$ and the next is $c=(M-2a_0)^2$, with $a_0=\min_i m_i$. Indeed at a nonzero critical resultant every vector is parallel or antiparallel to it. Orienting the resultant positively, the largest length below $M$ requires reversing one shortest vector. Write $j$ for the multiplicity of $a_0$. If the inversion exchanges these two squared lengths, its numerator must be $cM^2$. We keep the Cauchy-transform prefactor of \eqref{cancel} up to a constant.

\begin{theorem}\label{rigidsaddle}
For $T<M^2$ sufficiently close to $M^2$ and a real constant $\kappa$, form
\[
       \frac{M^2}{T}k_m(cM^2/T)+\kappa k_m(T).
\]
This expression extends to a $C^3$ function at $M^2$ if and only if the four masses are equal and $\kappa=4$. In that case it extends real analytically. For arbitrary masses the unique constant cancelling the leading square root is $\kappa=j$.
\end{theorem}

\begin{proof}
Scale all lengths by $1/(M-a_0)$. This divides the argument by $(M-a_0)^2$ and multiplies both densities by the same constant. Write the rescaled masses as $a,b_1,b_2,b_3$, with
\[
 a=\frac{a_0}{M-a_0}\le\frac13,\qquad
 \sum_i b_i=1,\qquad b_i\ge a.
\]
Use $T$ for the rescaled argument, so the upper endpoint is now $(1+a)^2$. Denote by $K(u)$ the squared-length density of the last three steps. By Proposition~\ref{rotate}, $K$ has a one-sided analytic expansion
\[
 K(1-z)=K_0(1+Az+Bz^2+O(z^3)),\qquad K_0>0 .
\]
We shall need
\begin{equation}\label{jet3}
 A=\frac{3+\sum_i b_i^{-1}}{16},\qquad
 B=\frac{21}{32}\quad\text{if all }b_i=1/3.
\end{equation}

To see this, fix one of the three angles. After making the quadratic form of Proposition~\ref{rotate} the Euclidean norm squared, write the displacement as $r\xi$, with $\xi$ uniform on the circle. For an angle difference let $r d_{il}(\xi)$ denote its value. The squared norm of this linear functional is $b_i^{-1}+b_l^{-1}$ by inversion of the quadratic matrix. The squared-length deficit is
\[
 r^2-Vr^4+Wr^6+O(r^8),\quad
 V=\frac1{12}\sum_{i<l}b_i b_l d_{il}^4,\quad
 W=\frac1{360}\sum_{i<l}b_i b_l d_{il}^6 .
\]
Solving for $r^2$ at deficit $z$ and differentiating the sublevel area gives $A=2\mathbb E V$ and $B=3\mathbb E(2V^2-W)$. The fourth moment of one circle coordinate is $3/8$, which gives \eqref{jet3} for $A$. For equal steps the three functionals have length $\sqrt6$ and their unoriented axes have spacing $\pi/3$, by the same inverse matrix. Summing the fourth powers gives $V=3/8$ identically. The sixth moment $5/16$ gives $\mathbb E W=1/16$, proving the stated $B$.

Put $w=\sqrt T$, $L=1-(w-a)^2$, $R=(w+a)^2-1$,
$U=(1+a)^2/T$ and $D=(1-a^2)/T$. Near the endpoint $L$ is a local parameter, $R>0$ and $w=a+\sqrt{1-L}$. Conditionally on the last three steps having squared length $u$, adding the step $a$ gives the arcsine density
\[
 \frac1{\pi\sqrt{((w+a)^2-u)(u-(w-a)^2)}}
\]
on the interval where both factors are positive. Integrating in $u$ yields
\[
 k_m(T)=\frac1\pi\int_0^L
        \frac{K(1-y)}{\sqrt{(R+y)(L-y)}}\,dy .
\]
Here and in the rest of the proof $k_m$ refers to the rescaled vector. For the inverted length $w'=(1-a^2)/w$ the two integration limits are
\[
         (w'-a)^2=1-DR,\qquad (w'+a)^2=1+DL.
\]
Thus, modulo a smooth function at $L=0$, the inverted density is
\[
 k_m((w')^2)\equiv-\frac j\pi\int_0^L
       \frac{K(1+Dy)}{\sqrt{(R+y)(L-y)}}\,dy .
\]
Indeed localise near the critical point where the selected shortest step is reversed. The other three are aligned near $u=1$. Continue the germ of $K$ smoothly across $1$ and insert a smooth cutoff equal to one near $1$ with support separated from the lower limit. The integral with the extended density through $1+DL$ is smooth by the substitution of a squared variable at its moving upper limit. Subtract the artificial tail $1<u<1+DL$ by putting $u=1+Dy$. This gives the indicated negative integral for one saddle. The other $j-1$ saddles have disjoint neighbourhoods and identical contributions by permutation. The remaining angular region is regular, so its contribution with a smooth cutoff is smooth. This local argument also applies when the lower integration limit meets a different critical configuration.

Taking $y=Lx$ shows that the term of order $\sqrt L$ cancels precisely for $\kappa=j$. With that choice the entire non-smooth part is
\[
 \frac{2jK_0\sqrt L}{\pi\sqrt{4a(1+a)}}\,\mathbb E
 \left[\sqrt{\frac{4a(1+a)}{R+Lx}}\,
   \frac{K(1-Lx)-U K(1+DLx)}{K_0}\right],
\]
where $x$ has density $1/(2\sqrt{1-x})$ on $(0,1)$. The expectation is analytic in $L$. Its linear coefficient is
\[
                     \frac{4A-3}{3(1+a)}.
\]
Vanishing of this coefficient is necessary for $C^2$ regularity. By \eqref{jet3} and Cauchy--Schwarz it requires $b_1=b_2=b_3=1/3$. With these values the quadratic coefficient is
\[
                     \frac{(3a-1)(3a+1)}{60a(1+a)^2}.
\]
For the two coefficient calculations, use $\mathbb E x=2/3$, $\mathbb E x^2=8/15$ and
\begin{align*}
 U&=1+\frac L{1+a}+\frac{4+a}{4(1+a)^2}L^2+O(L^3),\\
 D&=\frac{1-a}{1+a}U,\qquad
 R=4a(1+a)-(1+2a)L+O(L^2).
\end{align*}
In the quadratic calculation the inverse square root is needed only to first order, since the difference of densities has zero constant term. A nonzero quadratic coefficient produces $L^{5/2}$ and rules out a $C^3$ extension. Hence $a=1/3$. Conversely in the equal case rescaling \eqref{cancel} proves analytic cancellation, with $j=4$.
\end{proof}

The theorem addresses the two largest critical values and a single constant multiplier. It places no restriction on transformations involving a different pair of critical values or general algebraic coefficients.

\section{An independent integral for the cut}
Group the rapidities into two pairs and let $a,b$ be their respective invariant masses. The internal rapidity differences $d_1,d_2$ satisfy $a=2\cosh(d_1/2)$ and $b=2\cosh(d_2/2)$. Together with the difference of the two mean rapidities these coordinates have absolute Jacobian one, with one external rapidity fixed. Integrating out the relative boost in $T=a^2+b^2+2ab\cosh y$ gives
\[
 \rho(T)=32\int_{\substack{a,b\ge2\\a+b\le\sqrt T}}
 \frac{da\,db}{\sqrt{(a^2-4)(b^2-4)(T-(a+b)^2)(T-(a-b)^2)}} .
\]
For $w=\sqrt T-4$ put $a=2+wu^2$ and $b=2+w(1-u^2)\sin^2 v$. Then
\[
 \rho(T)=128\sqrt w\int_0^1\int_0^{\pi/2}
 \frac{dv\,du}{\sqrt{(a+2)(b+2)(\sqrt T+a+b)(T-(a-b)^2)}} .
\]
This representation gives a direct quadrature at physical energies, without analytic continuation of a measured density. The comparison in Proposition~\ref{rotate} allows unequal masses. Theorem~\ref{rigidsaddle} gives the obstruction to extending the reciprocal cancellation with a constant multiplier.

\section{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935187}{10.5281/zenodo.25935187}. The archive README lists the scripts and gives the commands for reproducing the checks.

The script \texttt{threshold.py} computes the half-integral Frobenius solution in rational arithmetic and compares it with product Simpson quadrature at three energies. It also checks the multinomial recurrence by direct summation. The numerical comparison tests the factor in \eqref{var} through the independently normalized solution. The separate program \texttt{monodromy.py} continues the Taylor data of $F$ around each singularity by steps of at most $15\%$ of the distance to the closest singularity. At $T=17,20,22$ the two variations, after normalization to $\rho$, agree to within $2\cdot10^{-14}$ in the reported double-precision calculation. Their differences from the product quadrature are below $5\cdot10^{-12}$. These are observed discrepancies and carry no rigorous error bound.

\section{Open questions}
Theorem~\ref{rigidsaddle} treats a constant multiplier and the outer two critical values. Are there unequal masses for which an algebraic multiplier gives a relation between the corresponding monodromy variations? When several saddle values coalesce, which combinations of vanishing cycles are detected by other angular weights?

\end{document}